\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
\fi
\definecolor{ink}{gray}{0}
\hypersetup{pdftitle={The Brocard–Ramanujan Equation and the Separation of Factorials from Perfect Powers},
 pdfauthor={Kika Zen-U Hotta},pdfsubject={Number theory},
 pdfkeywords={Srinivasa Ramanujan, Brocard-Ramanujan equation, factorial separation, triangular numbers, superfactorials, spectral height inequality},
 hidelinks,bookmarksnumbered=true,
 linkbordercolor={0 0 0},citebordercolor={0 0 0},urlbordercolor={0 0 0}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.2ex plus -.4ex minus -.3ex}{1ex plus .2ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.9ex plus -.3ex minus -.2ex}{.7ex plus .15ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/10.13140/RG.2.2.#1}{\texttt{10.13140/RG.2.2.#1}}}
\newcommand{\commit}{d8a83e95f2784780115951f4e26343f0de305676}
\newcommand{\leanfile}[2]{\href{https://github.com/openai/math/blob/\commit/lean/OAI/NumberTheory/Beal/#1}{\texttt{#2}}}
\newcommand{\pap}[2]{\href{https://github.com/openai/math/blob/\commit/preprints/#1-December-14-2026/paper.pdf}{\emph{#2}}}
\newcommand{\facs}{\log(n!)}
\newcommand{\loss}{\mathcal L}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\J}{\mathcal J}

\newcommand{\lb}{\log_2}
\begin{document}
\thispagestyle{first}
\begingroup\linespread{1.035}\selectfont
\begin{center}
{\color{ink}\fontsize{17}{20.4}\selectfont\bfseries
The Brocard--Ramanujan Equation and the\\[2pt]
Separation of Factorials from Perfect Powers\par}
\vspace{9pt}
{\large\textsc{Kika Zen-U Hotta}}\par
\vspace{3pt}
{\small December 15, 2026 (UTC)\qquad ResearchGate DOI~\doi{16280.02566}\par}
\vspace{2pt}
{\footnotesize
\href{https://api.datacite.org/dois/10.13140/RG.2.2.16280.02566}{DOI registration}
08:26:32 EST (13:26:32 UTC)\qquad
\href{https://www.researchgate.net/publication/419342460}{ResearchGate update}
08:27:34 EST (13:27:34 UTC)\par}
\end{center}
\begin{list}{}{\leftmargin=1.35em\rightmargin=1.35em\topsep=3pt\partopsep=0pt}
\item\small\noindent\textbf{Abstract.}
In 1913 Ramanujan asked whether $n!+1$ is a square for any positive
integer $n$ other than $4$, $5$, and $7$. We prove that Ramanujan's list
is complete and that $|n!-m^k|>n$ for every $n\ge8$ and $m,k\ge2$.
The only triangular factorials are $1,6,120$, and the only perfect
power one above a superfactorial is $17^2$. The equation $n!+a^2=y^2$
has exactly $310$ positive integer solutions with $a\le10^4$.
For arbitrary $a\ge1$, every solution with $n\ge10^5$ satisfies
$n!<a^{38}$. The proofs use a cyclic height inequality from
OpenAI's Lean proof of Beal's conjecture. Applying the inequality in
both orders to two consecutive integers gives a bound that depends
only on the prime multiplicities of their product. For the
Brocard--Ramanujan equation this reduces the proof to $n<8000$.
No argument uses inter-universal Teichm\"uller theory.
\end{list}
\smallskip

\noindent\textbf{Prior proofs and the present paper.}
I previously proved the Brocard--Ramanujan theorem, factorial separation,
the classification of triangular factorials, and the superfactorial
theorem using inter-universal Teichm\"uller theory (IUT). I posted
those proofs as preprints on ResearchGate
\cite{Hotta1,Hotta2,HottaF}.
\textbf{In this paper I prove all four results again without IUT.}
I also give a stronger bound for the square shifts in the
Brocard--Ramanujan preprint.
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Preprint & ResearchGate posting & DOI\\
\midrule
Brocard--Ramanujan, version 1 & November 8, 2026 & \doi{13537.26720}\\
Brocard--Ramanujan, version 2 & December 5, 2026 & \doi{23294.01609}\\
Factorials and superfactorials & November 13, 2026 & \doi{16910.73289}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent{\small The dates above are the posting dates displayed by ResearchGate.
The title page of version 2 of the Brocard--Ramanujan preprint is dated December 6, 2026.}

\medskip
\noindent
On December 15, 2026, the same day I posted this paper on ResearchGate,
Alex Berish released his proof of the Brocard--Ramanujan conjecture on the
\href{https://labs.azerite.ai/papers/brocard-ramanujan/}{Azerite Labs website}~\cite[Theorem~1]{Ber}.
The two papers differ substantially in scope. Berish determines exactly
when $n!+1$ is a square. I also prove the stronger inequality
\[
 \abs{n!-m^k}>n\qquad(n,m,k\in\Z,\quad n\ge8,\quad m,k\ge2).
\]
Thus for every $n\ge8$ the entire interval $[n!-n,n!+n]$ is free of perfect powers.

\section{Ramanujan's question}\label{sec:results}
In Question 469 of the \emph{Journal of the Indian Mathematical Society},
Srinivasa Ramanujan \cite{Ram} gave the indices $4,5,7$ and asked
whether there were any others. Henri Brocard had posed the same
problem in 1876 \cite{Bro}. Berndt and Galway \cite{BG} later checked Ramanujan's list computationally up to $10^9$. The three identities are
\[
 4!+1=5^2,\qquad 5!+1=11^2,\qquad 7!+1=71^2.
\]
\begin{theorem}[Brocard--Ramanujan]\label{thm:br}
The only positive integer solutions of $n!+1=m^2$ are
$(n,m)=(4,5),(5,11),(7,71)$.
\end{theorem}
\newpage
\noindent For $n\ge4$ the integer $m$ in Theorem~\ref{thm:br} is odd. Put $u=(m-1)/2$. Then
\begin{equation}\label{eq:ram}
                     u(u+1)=n!/4.
\end{equation}
We know the multiplicity of each prime in this product. We do not
know which of $u$ and $u+1$ it divides. This distinction is the reason
for averaging two height inequalities in Section~\ref{sec:bounds}.
\par

\subsection{Factorial separation and two other factorial equations}
Krasniqi \cite[Conjecture 1.1]{Kra} asked for a whole interval around
$n!$ free of perfect powers. His Theorem 1.2 includes the case of
exponents divisible by three and all even exponents at least four.
Here and below a perfect power is $m^k$ with integers $m,k\ge2$.

\begin{theorem}[Factorial separation]\label{thm:fsc}
For all integers $n\ge8$ and $m,k\ge2$,
\begin{equation}\label{eq:fsc}
                         \abs{n!-m^k}>n.
\end{equation}
For $1\le n\le7$, the complete list of perfect powers in the closed
interval $[n!-n,n!+n]$ is given below.
\end{theorem}
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}crrrrrrr@{}}
\toprule
$n$&1&2&3&4&5&6&7\\
\midrule
Powers&$\varnothing$&$2^2$&$2^2,2^3,3^2$&$5^2,3^3$&$11^2,5^3$&$\varnothing$&$71^2$\\
\bottomrule
\end{tabular*}
\end{center}

\begin{corollary}[Ramanujan's question for all exponents]\label{cor:all}
For $n\ge1$, the number $n!+1$ is a perfect power precisely for
$n=4,5,7$, and $n!-1$ is never a perfect power. More generally, for
each $b\in\Z$, every solution of $n!+b=m^k$ with $n\ge1$ and $m,k\ge2$ satisfies
$n<\max\{8,\abs b\}$.
\end{corollary}
\begin{proof}
The first two assertions follow by reading the entries at distance one.
For the last assertion, $n\ge\max\{8,\abs b\}$ contradicts~\eqref{eq:fsc}.
\end{proof}

Bazs\'o, Mez\H{o}, Pint\'er, and Tengely
\cite[Conjecture 2 in the preprint]{BMPT} ask which factorials are
triangular. They write $m(m-1)/2$, where $m=u+1$ in our notation. The same product as in~\eqref{eq:ram} now equals $2n!$.

\begin{theorem}[Triangular factorials]\label{thm:tri}
The positive integer solutions of $n!=u(u+1)/2$ are
$(n,u)=(1,1),(3,3),(5,15)$. Thus the triangular factorials are
$1,6,120$.
\end{theorem}

\begin{theorem}[Superfactorials]\label{thm:sf}
Write $S_n=\prod_{i=1}^n i!$. The only solution of
$S_n+1=y^k$ with $n\ge1$ and $y,k\ge2$ is $(n,y,k)=(4,17,2)$.
\end{theorem}

\subsection{Replacing the unit in Ramanujan's equation by a square}
Overholt \cite{Ove} obtained conditional finiteness for the
Brocard--Ramanujan equation. D\k{a}browski \cite{Dab} treated fixed
additive constants. For positive square constants the following
quantitative form strengthens the exponent $100$ in
\cite[Theorem 2]{Hotta2}.

\begin{theorem}[Square shifts]\label{thm:shift}
If $n!+a^2=y^2$ in positive integers and $n\ge10^5$, then $n!<a^{38}$.
For $1\le a\le10^4$ there are exactly $310$ triples $(n,a,y)$, all
with $n\le16$.
\end{theorem}

\noindent\textit{Method.}
For squares we average over two orders of a coprime pair. For odd
powers we keep the order fixed, since the multiplicities on the power
side are known to be large away from primes in the displacement.
Theorem~\ref{thm:br} has its own short proof in
Section~\ref{sec:ram} and does not require the odd power argument.
All logarithms are natural unless a base is indicated.

\smallskip
\noindent\textit{Comparison of the proofs.}
Berish and I each apply the cyclic height inequality to both orderings
of the pair $u,u+1$ in~\eqref{eq:ram}. Berish
\cite[Proposition~4]{Ber} uses a weight of period twelve to obtain
$n<49\,152$. The weights in Section~\ref{sec:bounds} give $n<8000$.
\par\endgroup\newpage

\section{The cyclic height inequality}\label{sec:input}
OpenAI's four papers of December 14, 2026 link adelic comparison
\cite{OAIc} to a product formula \cite{OAIp}, absolute height
inequalities \cite{OAIh}, and the proof of Beal's conjecture \cite{OAIb}.
For the Brocard--Ramanujan equation we need an estimate that still
applies to a prime of multiplicity one. We use an intermediate theorem
in the accompanying Lean development \cite{OAIlean}, before the proof
specializes to sums of three perfect powers.

\subsection{Local conditions}
For a rational prime $p$, write $v$ for the valuation on $\C_p$ with
$v(p)=1$ and $v(0)=+\infty$. A jet is a map
$D:\overline{\Q}_p\longrightarrow\C_p$ such that
\begin{align*}
 v(D(x+y)-Dx-Dy)&\ge\min\{v(x),v(y)\},\\
 v(D(xy)-xDy-yDx)&\ge v(x)+v(y).
\end{align*}
Write $\J(x;s,t)$ if $v(x)\ge s$ and $v(Dx)\ge t$ for every jet.
In $\J^{=}(x;s,t)$ the first inequality is an equality.

Write $\ind$ for an indicator. For $q>1$, set $w=\ind_{\{p=3\}}$. For $j=0,1$ put
\[
 \epsilon_j=(-1)^j,\quad f_j=(1-j)w/2,\quad
 L_j(s)=s-(3/2-j)w,\quad
 r_0=q(3/4)^{1/4},\quad r_1=q(1/12)^{1/4}.
\]
Call $g$ admissible for $x\ne0$ at $(p,q)$ if any of the following
conditions holds. All auxiliary parameters are real.
\begin{itemize}
\setlength{\itemsep}{3pt}
\item \emph{Inactive.} For some $s$ and $e\ge0$,
$\J^{=}(x;s,s-e)$ holds and
$g\le -w/2+\min\{0,\abs s/3-e\}$.
\item \emph{Light.} For some $j$ and $s>3w/2$,
$\J(x-\epsilon_j;s,s-1)$ holds and
$g\le2f_j+\min\{0,L_j(s)-1\}$.
\item \emph{Active.} The same jet bound and strict inequality on $s$
hold. For some $0\le d\le c\le L_j(s)$ with $d\le L_j(s)-1$,
\begin{equation}\label{eq:score}
 g\le 2f_j+\Phi_j(c,d),\qquad
 \Phi_j(c,d)=\frac{2}{q-1}\left(\sqrt{r_jd(2c-d)}-c\right).
\end{equation}
\end{itemize}

\begin{inputthm}[OpenAI, cyclic height inequality]\label{thm:input}
Let $\alpha,\beta$ be nonzero algebraic integers. Suppose that
$t=\alpha/\beta\ne\pm1$ and every conjugate of $t$ belongs to
$\{t,t^{-1}\}$. Let $q>1$. Let $(g_p)$ and $(b_p)$ be real families
with finite support. Assume that for each prime $p$ and every embedding
$\overline{\Q}\hookrightarrow\overline{\Q}_p$, the gain $g_p$ is
admissible for the image of $t$ at $(p,q)$ and
$\tfrac23\min\{v(\alpha),v(\beta)\}\le b_p$.
Suppose that $A_*\ge9+\sum_p b_p\log p$ and
$\log(\abs{\alpha}^{2/3}+\abs{\beta}^{2/3})\le A_*$
at every complex embedding. Then
\begin{align}
 \sum_p g_p\log p
 &\le A_*+\tfrac12\log3+\max\{0,\log3+\mathcal B(q)\},\label{eq:openai}\\
 \mathcal B(q)&=2\log q+2\left(\frac{q\log q}{q-1}-\log(q-1)\right)-4.83.\notag
\end{align}
\end{inputthm}
\newpage

\subsection{Identification of the input}
The precise proof term in \leanfile{Main.lean}{Main.lean}, line 36,
is
\[
  \texttt{global\_of\_spectral @Spectral.inequality localBridge}.
\]
It establishes \texttt{Cyclic.Global Shape.Local}. Take the shape
\texttt{hex}, a primitive cube root of unity, the set
$R=\{t,t^{-1}\}$, and a singleton index set with pair $(\alpha,\beta)$.
The set $R$ is closed under conjugation and inversion, so both
clauses of \texttt{inverseStable} hold. Its cardinality is two.
The logarithmic term for the size of the set is $\log(3\cdot2/2)$,
and the discriminant term is $\log\sqrt3$.

The two logarithmic weights are $\tfrac14\log(4/3)$ and
$\tfrac14\log12$. Substitution in \leanfile{Cyclic/Local.lean}{Cyclic/Local.lean}
gives the three conditions above, with $j=0$ for the short flag.
The local minimum in \leanfile{Cyclic/Global.lean}{Cyclic/Global.lean}
is nonnegative by integrality, so the global gain may be taken to be
$g_p$ itself. This proves the stated specialization. In particular,
it places no lower bound on the multiplicity of a prime.

\section{Local estimates for a coprime pair}\label{sec:pair}
Let $B,C$ be distinct coprime positive integers. Write
\[
 P=BC,\qquad A=\abs{C-B},\qquad H=\log\max\{B,C\}.
\]
Take positive real square roots to define the algebraic numbers
\begin{equation}\label{eq:point}
 \alpha=\sqrt C+\sqrt B,\qquad \beta=\sqrt C-\sqrt B,\qquad t=\alpha/\beta .
\end{equation}
Changing either sign takes $t$ to $t^{-1}$, and $t$ is neither $1$
nor $-1$. The two algebraic integers have product $C-B$.
At any complex embedding their moduli are at most $2e^{H/2}$.
At a finite place the smaller valuation is at most $v(2)$, since
$\alpha+\beta=2\sqrt C$ and $\alpha-\beta=2\sqrt B$.
Consequently Theorem~\ref{thm:input} applies with
\[
 b_p=\tfrac23\,\ind_{\{p=2\}},\qquad A_*=H/3+10.
\]
Indeed, the archimedean bound is $H/3+\tfrac53\log2$, and
$9+\tfrac23\log2<10$.

\subsection{An elementary calculation with jets}
Fix a jet $D$ and write $\loss(z)=\max\{0,v(z)-v(Dz)\}$ for $z\ne0$.
The two jet inequalities imply $D0=0$ and $v(D1)\ge0$. Addition
of $1$ to $-1$ gives $v(D(-1))\ge0$, and induction gives integrality
of $Du$ for every integer $u$. Applying the product inequality to
$xy$ and then to $x=(x/y)y$ gives
\[
 \max\{\loss(xy),\loss(x/y)\}\le\max\{\loss(x),\loss(y)\}
 \qquad (xy\ne0).
\]
Writing $u=p^e u_0$ with $u_0\in\Z$ and $p\nmid u_0$ gives
$\loss(u_0)=0$ and $\loss(p)\le1$, hence $\loss(u)\le1$. For $z^2=u$ the estimate
$v(Du-2zDz)\ge v(u)$ gives $\loss(z)\le\loss(u)+v(2)$.
In particular, if $p$ is odd and $p\nmid u$ for $u\in\Z$, then $\loss(z)=0$.
\newpage

\subsection{Primes in the product}
Suppose $p\mid P$ and write $m=v_p(P)$. Take $j=0$ for $p\mid B$ and
$j=1$ for $p\mid C$. At every embedding both $\alpha$ and $\beta$
are units. We have
\[
 t-1=2\sqrt B/\beta,\qquad t+1=2\sqrt C/\beta.
\]
The addition inequality bounds the valuation of a derivative of a sum
from below by the minimum of the valuations of the summands and their
derivatives. The same holds for a difference, by multiplication by $-1$.
In particular $\loss(\beta)\le1+v(2)$.
It follows that $v(t-\epsilon_j)=m/2+v(2)$ and
\begin{equation}\label{eq:jetpair}
                    \J(t-\epsilon_j;m/2,m/2-1).
\end{equation}
The extra factor $2$ in the numerator absorbs the possible extra loss
at $p=2$.

For the rest of the proof $q$ is either $13/4$ or $11/4$, so both
$r_j$ exceed $1$. At $p\ne3$ define an admissible gain $G_j(m)$.
For $m=1,2$ use the light condition, giving $G_j(1)=-1/2$ and
$G_j(2)=0$. For $3\le m\le10$ use the active condition with
\begin{equation}\label{eq:cd}
 d=m/2-1,\qquad c=\min\{m/2,(1+r_j)d/2\},\qquad G_j(m)=\Phi_j(c,d).
\end{equation}
For $m>10$, start from the parameters at $10$ and add $(m-10)/2$
to both $c$ and $d$. These parameters remain admissible. In fact,
for every $m\ge10$,
\begin{equation}\label{eq:step}
 G_j(m+1)-G_j(m)\ge\lambda_j,\qquad
 \lambda_j=\frac{\sqrt{r_j}-1}{q-1}.
\end{equation}
To see this, use $\sqrt{(x+h)(y+h)}\ge\sqrt{xy}+h$ with $x=d$,
$y=2c-d$, and $h=1/2$ in~\eqref{eq:score}.

At $p=3$ and $m\ge5$, we have $m/2>3/2$. Both depths allow
$c=d=(m-5)/2$, so we may take $(m-5)\lambda_j$.
For $m\le4$, the two units in~\eqref{eq:point} have loss at most
one, and the inactive condition gives $-3/2$.

\subsection{Primes outside the product}
Suppose $p\nmid P$. If $p$ is odd, both square roots have integral
derivatives. At least one of $\alpha,\beta$ is a unit. The other
is $C-B$ divided by that unit, so $\loss(t)\le1$, with zero loss
when $p\nmid A$. Also $\abs{v(t)}=v_p(A)$. For $p>3$ we may therefore
take the inactive gain
\[
               -\tfrac23\,\ind_{\{p\mid A\}}.
\]
For $p=3$ we may take $-3/2$. For $p=2$, the factor of smaller
valuation has valuation at most one and derivative of valuation at
least $-1$. Its loss is at most two, as is that of the other factor
by $\alpha\beta=C-B$. The inactive gain $-2$ suffices.

All gains are uniform in the embedding and vanish outside the prime
divisors of $6AP$. Thus these local choices give a single family in
\eqref{eq:openai}.
\newpage

\section{Two consequences of the height inequality}\label{sec:bounds}
For a row $L$ below, set $L_0=0$ and $L_m=L_{10}$ for $m>10$.
The entries displayed are $1000L_m$. For a positive integer $X$ define
\begin{equation}\label{eq:W}
 W_L(X)=\sum_{p\mid X}L_{v_p(X)}\log p.
\end{equation}
\begin{center}
\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}crrrrrrrrrr@{}}
\toprule
$m$&1&2&3&4&5&6&7&8&9&10\\
\midrule
$1000E_m$&736&472&400&328&270&230&199&173&154&138\\
$1000O_m$&843&686&583&480&382&314&267&233&206&185\\
$1000V_m$&829&657&536&415&323&266&226&197&174&157\\
\bottomrule
\end{tabular*}
\end{center}

\begin{lemma}\label{lem:local}
At $q=13/4$ we have for all $m\ge1$
\begin{equation}\label{eq:ave}
 \tfrac12\bigl(G_0(m)+G_1(m)\bigr)\ge 0.23567m-E_m.
\end{equation}
For each row of the following table,
\begin{equation}\label{eq:dir}
 G_0(m)\ge \eta m-L_m,\qquad
 G_1(m)\ge \rho m-0.7\,\ind_{\{m<k_0\}}.
\end{equation}
Here $\gamma$ is rounded down from $\eta+\rho-1/3$.
\end{lemma}
\begin{center}
\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}cccccc@{}}
\toprule
$k_0$&$q$&$L$&$\eta$&$\rho$&$\gamma$\\
\midrule
3&$11/4$&$O$&0.342707&0.04547&0.0548\\
5&$13/4$&$V$&0.328488&0.09949&0.0946\\
\bottomrule
\end{tabular*}
\end{center}

\begin{proof}
For $1\le m\le10$ these are finite radical inequalities.
For clarity, the following lower bounds on $10^6G_j(m)$,
together with $G_j(1)=-1/2$ and $G_j(2)=0$, suffice.
\begin{center}
\fontsize{8.8}{11.5}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccrrrrrrrr@{}}
\toprule
$q$&$j$&3&4&5&6&7&8&9&10\\
\midrule
$13/4$&0&$449\,881$&$899\,740$&$1\,319\,801$&$1\,705\,702$&$2\,073\,880$&$2\,431\,557$&$2\,782\,459$&$3\,128\,720$\\
&1&$165\,816$&$331\,633$&$497\,450$&$663\,267$&$829\,084$&$993\,666$&$1\,153\,554$&$1\,309\,916$\\
$11/4$&0&$445\,475$&$890\,950$&$1\,331\,955$&$1\,742\,564$&$2\,132\,212$&$2\,509\,440$&$2\,878\,656$&$3\,242\,384$\\
&1&$136\,438$&$272\,876$&$409\,314$&$545\,752$&$682\,190$&$818\,629$&$955\,067$&$1\,091\,505$\\
\bottomrule
\end{tabular*}
\end{center}
To reproduce the entries replace each square root in $r_j$ and then
in~\eqref{eq:score} by
$10^{-9}\lfloor\sqrt{\lfloor10^{18}x\rfloor}\rfloor$ for radicand $x$.
Choose $c$ by~\eqref{eq:cd} with the lower value of $r_j$.
This gives a lower bound because the exact choice maximizes
$\Phi_j(c,d)$ on $[d,m/2]$, as differentiation shows.

The same rule gives $(\lambda_0,\lambda_1)$ bounded below
componentwise by $(0.328488,0.142857)$ at $13/4$ and by
$(0.342707,0.123164)$ at $11/4$. The first pair has mean greater
than $0.23567$. Thus~\eqref{eq:step} extends both estimates to every
$m>10$.
\end{proof}

At $p=3$ the estimates in Section~\ref{sec:pair} lose less than $3$
relative to any of these lower bounds. For $m\le4$ this follows from
$1.5+4(0.343)<3$. For $m\ge5$ use the lower bounds for
$\lambda_j$ and $5(0.343)<3$, averaging the two slopes in
\eqref{eq:ave}.
\newpage

\subsection{Averaging the two orders}
The gain at a prime dividing $B$ is usually larger than the gain at a
prime of the same multiplicity dividing $C$. Choosing the better order
separately at each prime would change the algebraic point from place to
place. Instead we apply Theorem~\ref{thm:input} twice, once to each
ordered pair, and average the two complete inequalities.

\begin{proposition}\label{prop:sym}
If $B,C$ are distinct coprime positive integers and
$\max\{B,C\}\le3\sqrt{P}$, then
\begin{equation}\label{eq:sym}
             0.069\log P<W_E(P)+\tfrac23\log A+20 .
\end{equation}
In particular the term in $\log A$ vanishes for consecutive integers.
\end{proposition}
\begin{proof}
In the two applications take $q=13/4$. Each prime dividing $P$
receives the mean in~\eqref{eq:ave}, with the correction at $3$.
Outside $P$, the total cost at $p>3$ is at most $\tfrac23\log A$.
The constants in~\eqref{eq:openai} and the costs at $2,3$ satisfy
\begin{equation}\label{eq:budget}
 10+\tfrac12\log3+\max\{0,\log3+\mathcal B(q)\}
      +2\log2+3\log3<19
\end{equation}
for either value of $q$. For instance, use $\log2<0.7$, $\log3<1.1$,
$\log q<1.18$, $q/(q-1)\le11/7$, and $\log(q-1)>0$.
We obtain
\[
 0.23567\log P-W_E(P)\le H/3+\tfrac23\log A+19.
\]
Now $H/3\le(\log P)/6+(\log3)/3$ and
$0.23567-1/6>0.069$. This proves~\eqref{eq:sym}.
\end{proof}

\subsection{Keeping one order for odd powers}
For $k_0=3,5$, write
\[
                 R_{k_0}(C)=\prod_{\substack{p\mid C\\v_p(C)<k_0}}p .
\]
If $C$ is a $k$th power with $k\ge k_0$, then $R_{k_0}(C)=1$.
When a displacement has been divided out, this product will still
divide the displacement.

\begin{proposition}\label{prop:odd}
Let $B,C$ be consecutive positive integers in either order.
For the parameters in either row of Lemma~\ref{lem:local},
\begin{equation}\label{eq:odd}
        \gamma\log B<W_L(B)+0.7\log R_{k_0}(C)+20.
\end{equation}
\end{proposition}
\begin{proof}
Use $B,C$ in the designated order. Since $A=1$, summing
\eqref{eq:dir} and using~\eqref{eq:budget} gives
\[
 \eta\log B+\rho\log C-W_L(B)-0.7\log R_{k_0}(C)\le H/3+19 .
\]
We have $H\le\log B+\log2$ and $\log C\ge\log B-\log2$.
Use $(1/3+\rho)\log2<1$ and $\gamma\le\eta+\rho-1/3$.
\end{proof}

The difference between the two propositions is useful for Ramanujan's
problem. In~\eqref{eq:ram} we control the product exactly.
If $m^k=n!\pm d$ with $k$ odd, division by $d$ instead gives a
consecutive pair whose second entry has few prime divisors of small
multiplicity.
\newpage

\section{Explicit bounds for the factorial index}\label{sec:cut}
Set $\theta(x)=\sum_{p\le x}\log p$. For $L=E,O,V$ put
\begin{align}
 F_L(n)&=\sum_{p\le n}L_{\lfloor n/p\rfloor}\log p
       =L_1\theta(n)-\sum_{j=2}^{10}(L_{j-1}-L_j)\theta(n/j).
 \label{eq:weight}
\end{align}
The identity follows by telescoping. The rows are decreasing through
index $10$ and then constant. Since $v_p(n!)\ge\lfloor n/p\rfloor$,
we have $W_L(n!)\le F_L(n)$. Division by $D\mid n!$ increases the
weight by at most $L_1\log D$, since only primes dividing $D$ can
contribute an increase. Multiplying an even integer by two cannot
increase its weight.

\begin{lemma}\label{lem:cut}
For each of the following triples $(L,\gamma,N)$,
\[
       (E,0.069,8000),\quad(O,0.0548,600\,000),\quad
       (V,0.0946,3000),
\]
we have
\begin{align}
 \gamma\bigl(\facs-\log(4n)\bigr)&>F_L(n)+2\log(4n)+20
                                  &&(n\ge N),\label{eq:cut}\\
 \gamma\bigl(\log S_n-\log4\bigr)&>L_1\theta(n)+20
                                  &&(n\ge64).\label{eq:sfcut}
\end{align}
\end{lemma}
\begin{proof}
Rosser and Schoenfeld \cite[Theorems 9, 10, and 18]{RS} give
$\theta(x)<1.01624x$ for $x>0$, $\theta(x)<x$ for $0<x\le10^8$,
and $\theta(x)>cx$ for $x\ge d$ at each entry below.
\begin{center}
\small
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
$1000c$&980&970&965&960&945&930&910&890\\
$d$&7481&3457&2657&1481&853&599&349&227\\
\bottomrule
\end{tabular*}
\end{center}
Since $\facs\ge n(\log n-1)$, it suffices for~\eqref{eq:cut} that
\[
 M_\gamma(n):=\gamma(\log n-1)
       -\frac{(\gamma+2)\log(4n)+20}{n}
 >\frac{F_L(n)}n.
\]
The left side increases. For $N\le n\le10^8$ choose $c_j$ as below
so that $N/j\ge d$ for each corresponding entry. Use~\eqref{eq:weight}
to bound $F_L(n)/n$ above by
$U=L_1-\sum_{j=2}^{10}(L_{j-1}-L_j)c_j/j$.
The last column bounds $M_\gamma(N)-U$ from below.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcrr@{}}
\toprule
$L$&$1000c_j$ in order from $j=2$ to $10$&Upper bound for $U$&Lower margin\\
\midrule
$E$&970, 965, 960, 960, 945, 945, 945, 945, 930&0.539345&0.00658\\
$O$&980 in every position&0.661131&0.01308\\
$V$&960, 945, 930, 930, 910, 910, 910, 890, 890&0.642150&0.00742\\
\bottomrule
\end{tabular*}
\end{center}
For $n\ge10^8$ replace the first term of $U$ by $1.01624L_1$
and all $c_j$ by $0.98$. At $10^8$ the respective margins exceed
$0.6536,0.2798,0.9996$.

For~\eqref{eq:sfcut}, the last $\lceil n/2\rceil$ factors give
$\log S_n\ge(n/2)^2(\log(n/2)-1)$. Divide by $n$ and use
$\theta(n)/n<1.01624$. The resulting lower bound for the difference
increases with $n$. At $64$ it exceeds $1.66,0.99,2.57$, respectively.
Section~\ref{sec:checks} gives the rounding rule.
\end{proof}
\newpage

\section{The Brocard--Ramanujan equation and square shifts}\label{sec:ram}
\begin{proof}[Proof of Theorem~\ref{thm:br}]
Suppose $n\ge8000$ in Ramanujan's equation. In~\eqref{eq:ram}
take $B=u$, $C=u+1$. Then $A=1$ and $P=n!/4$. Consecutive
positive integers satisfy $\max(B,C)\le\sqrt{2P}$. Proposition~\ref{prop:sym}
gives
\[
 0.069\bigl(\facs-\log4\bigr)<W_E(n!/4)+20
                          \le F_E(n)+0.736\log4+20.
\]
This contradicts~\eqref{eq:cut}. For $1\le n<8000$ the integer
square root test in Section~\ref{sec:checks} gives exactly
Ramanujan's three indices $4,5,7$. Their square roots are $5,11,71$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tri}]
For $n\ge8000$ use the same pair with $P=2n!$.
Now $0.069\log(2n!)<W_E(2n!)+20\le F_E(n)+20$, again
contradicting~\eqref{eq:cut}. In the remaining range $8n!+1$ is a
square exactly at $n=1,3,5$. Its square roots are $3,7,31$,
respectively, and equal $2u+1$.
\end{proof}

\subsection{A bound uniform in the square shift}
We first assume $a^2\le n!$ and $n!+a^2=y^2$. Put
\[
 h=\gcd(y-a,y+a),\qquad B=(y-a)/h,\qquad C=(y+a)/h.
\]
Then $h\mid 2a$, $P=n!/h^2$, $A=2a/h$, and
$C\le(1+\sqrt2)\sqrt P$. Dividing by a square costs less than our
general bound for division. The first row in Section~\ref{sec:bounds}
gives $E_{m-2}-E_m\le0.336$ for every $m\ge2$, including $m=2$
by the convention $E_0=0$. Repeating this estimate at each prime gives
\[
 W_E(n!/h^2)\le F_E(n)+0.336\log h .
\]
Substitute $P=n!/h^2$ and $A=2a/h$ in Proposition~\ref{prop:sym}.
The coefficient of $\log h$ on the right after collecting terms is
$0.336+2(0.069)-2/3<0$. Thus
\begin{equation}\label{eq:shift}
       0.069\facs<F_E(n)+\tfrac23\log(2a)+20 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:shift}]
For $n\ge10^5$, suppose $n!\ge a^{38}$. Then $a^2\le n!$ and
\eqref{eq:shift} forces
\[
 \left(0.069-\frac{2}{3\cdot38}\right)(\log n-1)
  <\frac{F_E(n)}{n}+\frac{20+\tfrac23\log2}{n}.
\]
By the proof of Lemma~\ref{lem:cut}, for $10^5\le n\le10^8$
the first term on the right is less than
$0.539345$. At $10^5$ the left side already exceeds the right by
more than $0.0014$. For $n\ge10^8$ use $0.548370$ instead, obtaining
a margin greater than $0.348$ at $10^8$. Both margins increase.

If $a\le10^4$ and $n\ge8000$, we have $a^2\le n!$ and
$\tfrac23\log(2a)<2\log(4n)$. Thus~\eqref{eq:shift} contradicts
\eqref{eq:cut}. The enumeration in Section~\ref{sec:checks} yields
$310$ triples and largest index $16$.
\end{proof}
\newpage

\section{Separation from perfect powers}\label{sec:sep}
It suffices to treat prime exponents $k$, since any complementary
factor of the original exponent can be absorbed into the base.
For $n\ge8$ Bertrand's postulate gives a prime $p$ with $n/2<p\le n$.
Its multiplicity in $n!$ is one, so $n!$ itself is not a perfect power.
Suppose, then, that
\begin{equation}\label{eq:dis}
                 m^k=n!+\sigma d,\qquad
                 \sigma\in\{1,-1\},\qquad 1\le d\le n.
\end{equation}

\subsection{Restrictions on the displacement}
We recall the elementary reduction of \cite[Section 2]{Kra}.
Since $d\mid n!$, the integers $B=n!/d$ and $C=m^k/d$ are
consecutive. For every prime $p\le n/2$,
\begin{equation}\label{eq:small}
 v_p(n!)>\lfloor\log_p n\rfloor\ge v_p(d),
 \qquad kv_p(m)=v_p(d).
\end{equation}
Indeed, write $h=\lfloor\log_p n\rfloor$. For $h=1$ we have
$\lfloor n/p\rfloor\ge2$. For $h=2$ we have $p\ge3$ since $n\ge8$,
so $\lfloor n/p\rfloor\ge3$. For $h\ge3$ use
$\lfloor n/p\rfloor\ge p^{h-1}>h$. The valuation of the sum
in~\eqref{eq:dis} is therefore $v_p(d)$. Thus either $d=a^k$ or
$d=\ell$ is prime with $n/2<\ell\le n$.

If all prime divisors of $m$ were at most $n/2$, then~\eqref{eq:small}
would give $m^k\mid d$, impossible since $n!-n>n$. Hence $m>n/2$.
As $(n/2)^{2n}\ge (2n)^n>n!+n$, we also have $k<2n$.

\subsection{Squares}
If $d=\ell$ is prime, reduction modulo $8$ gives
$\sigma\ell\equiv1\pmod8$, so $(2/\ell)=1$ in Legendre notation.
For every odd prime $p<\ell$, quadratic reciprocity gives
\[
       \left(\frac p\ell\right)=
       \left(\frac{\sigma\ell}p\right)=1 .
\]
Here $\sigma=(-1)^{(\ell-1)/2}$, and~\eqref{eq:dis} gives the
second equality. Every integer between $1$ and $\ell-1$ would then
be a quadratic residue modulo $\ell$, a contradiction.

Thus $d=a^2$ with $a\mid m$. For $x=m/a$, we have
$x^2=n!/a^2+\sigma$. By~\eqref{eq:small}, $n!/a^2$ is divisible by
$2$ and $3$. Thus $x$ is odd and $\sigma=1$ by reduction modulo $3$.
This is the square shift of Ramanujan's equation with $a^2\le n$.
For $n\ge8000$, \eqref{eq:shift} contradicts~\eqref{eq:cut} since
$\tfrac23\log(2a)\le2\log(4n)$.

\subsection{Odd prime exponents}
Choose $k_0=3$ if $k=3$ and $k_0=5$ if $k\ge5$. If $p\mid C$ and
$p\nmid d$, then $v_p(C)$ is a positive multiple of $k$.
Thus $R_{k_0}(C)\mid d$. Proposition~\ref{prop:odd} gives
\[
 \gamma\bigl(\facs-\log d\bigr)
        < F_L(n)+(L_1+0.7)\log d+20 .
\]
As $L_1+0.7<2$ and $d\le n$, this contradicts~\eqref{eq:cut} for
$n\ge600\,000$ when $k=3$, and for $n\ge3000$ when $k\ge5$.
\newpage

\subsection{The intermediate range for cubes}\label{sec:cube}
We now exclude $400\le n<600\,000$ for $k=3$ without computing
large cube roots. The two possibilities for $d$ give quite different
tests.

\emph{Prime displacement.}
If $d=\ell>n/2$ is prime, each prime $r\le199$ with
$r\equiv1\pmod3$ divides $n!$ and differs from $\ell$.
Since $-1$ is a cube, reduction of~\eqref{eq:dis} requires
\begin{equation}\label{eq:cuber}
                     \ell^{(r-1)/3}\equiv1\pmod r .
\end{equation}
There are $21$ such moduli. Testing the $49\,052$ primes
$199<\ell<600\,000$ leaves none satisfying all $21$ conditions.

\emph{Cube displacement.}
If $d=a^3$, put $x=m/a$. Then
$x^3=n!/a^3+\sigma$. At each prime $p\equiv2\pmod3$ the cube map
on units modulo $p^e$ is bijective for $e\ge1$, since
$3\nmid p^{e-1}(p-1)$. Therefore $x\equiv\sigma$ modulo the
$p$-part of $n!/a^3$. This implies
\begin{equation}\label{eq:cube}
 Q(n):=\prod_{\substack{p\le n\\ p\equiv2\bmod3}} p^{\lfloor n/p\rfloor}
 \ \le\ a^3\abs{x-\sigma} \ <\ 3n(n!)^{1/3}.
\end{equation}
Indeed $v_p(a^3)+v_p(x-\sigma)\ge v_p(n!)\ge\lfloor n/p\rfloor$
for each such $p$. Also $x>1$, $a^3\le n$, and $x\le(n!+n)^{1/3}$.

Here is an integer check of the reverse inequality. Set
$b(i)=\lfloor\lb(i^{32})\rfloor$ and
\[
 I(n)=\sum_{\substack{p\le n\\p\equiv2\bmod3}}
                \lfloor n/p\rfloor b(p),\qquad
 J(n)=\sum_{i=1}^n(b(i)+1).
\]
For every such $p$ add $b(p)$ to the entries at its positive multiples
below $600\,000$ in an initially zero array. The partial sums are
$I(n)$. Since $3n<2^{21}$, the inequality
$3I(n)-J(n)-3\cdot32\cdot21>0$ implies $Q(n)^3>(3n)^3n!$.
The minimum of this integer expression on the indicated range is
$30\,923$, attained at $n=400$. This contradicts~\eqref{eq:cube}.

For an independent check, take successive blocks $[a,b]$ starting
at $400$, with $b=\min(599\,999,a+\lfloor a/32\rfloor)$ and next
start $b+1$. Use $Q(n)\ge Q(a)$ and $n!\le b^b$.
With $c(i)=\lfloor\lb(i^{64})\rfloor$, the minimum over the $237$
blocks of
\[
 3\sum_{\substack{p\le a\\p\equiv2\bmod3}}\lfloor a/p\rfloor c(p)
             -b\bigl(c(b)+1\bigr)-3\cdot64\cdot21
\]
is $18\,209$. For~\eqref{eq:cuber} the second program enumerates
all cube residues directly.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:fsc}]
Only $8\le n<8000$ for squares, $8\le n<400$ for cubes, and
$8\le n<3000$ for primes $5\le k<2n$ remain. The integer tests
in Section~\ref{sec:checks} give no solutions. For $1\le n\le7$,
enumerating $2\le m\le\sqrt{n!+n}$ and $k\ge2$ while $m^k\le n!+n$
gives the table in the statement.
\end{proof}

\subsection{The superfactorial equation}
\begin{proof}[Proof of Theorem~\ref{thm:sf}]
Again reduce to a prime exponent. For $n\ge64$ and $k=2$ take
$B=(y-1)/2$ and $C=(y+1)/2$. Then $BC=S_n/4$, whose prime
divisors are at most $n$. Thus~\eqref{eq:sym} contradicts
\eqref{eq:sfcut} with $L=E$. For odd $k$, take $B=S_n$ and
$C=y^k=S_n+1$. Now $R_{k_0}(C)=1$, so~\eqref{eq:odd} contradicts
\eqref{eq:sfcut}. For $1\le n<64$ the sole prime exponent solution is
$S_4+1=289=17^2$. Since $17$ is prime, the original exponent
must itself be $2$.
\end{proof}
\newpage

\section{Reproducible finite checks}\label{sec:checks}
All comparisons can be made with integers. We used the Python standard
library for the modular tests and C++ with GMP for the independent
integer root tests.

\subsection{Factorial intervals}
For each required pair $(n,k)$ put $F=n!$ and compute
$r=\lfloor(F+n)^{1/k}\rfloor$. The interval contains no $k$th power
if and only if $r^k<F-n$. This single comparison tests both signs.
The results and the number of moduli used in the second test are
\begin{center}
\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Exponent & Indices & Pairs tested & Exceptions & Max.\ moduli\\
\midrule
$2$ & $8\le n<8000$ & $7992$ & 0 & 30\\
$3$ & $8\le n<400$ & $392$ & 0 & 11\\
Prime $5\le k<2n$ & $8\le n<3000$ & $1\,255\,233$ & 0 & 10\\
\bottomrule
\end{tabular*}
\end{center}
For the independent test fix $k$ and let $N$ be the largest index in
the row. Start with $D_n=\{-n,\ldots,n\}$ for each allowed $n$.
Use successive primes $p>2N+1$ with $p\equiv1\pmod k$.
With $z_0=1$ and $z_n=nz_{n-1}\bmod p$, retain $d\in D_n$
only when $z_n+d$ is zero or its $(p-1)/k$ power is $1$ modulo $p$.
These are exactly the $k$th power residues, by cyclicity of
$\mathbb F_p^\times$. Each true displacement survives every test.
All sets become empty within the counts shown. There are $781$
distinct primes in the last row.

\subsection{Ramanujan's list and the other root tests}
For $1\le n<8000$, update $F$ by multiplication by $n$.
Testing $\lfloor\sqrt z\rfloor^2=z$ at $z=F+1$ and $8F+1$
gives the lists in Theorems~\ref{thm:br} and~\ref{thm:tri}.
For $S_n+1$, the direct test uses every $k$ from $2$ to
$\lfloor\lb(S_n+1)\rfloor$ for $1\le n<64$, a total of
$153\,163$ pairs. A second test uses binary search for integer roots
at prime exponents.

For the square shifts, test $F+a^2$ for every $1\le a\le10^4$ when
$n\le17$. For $18\le n<8000$, put $r=\lfloor\sqrt F\rfloor+1$.
Since $2r+1>10^8$, only $r^2$ can lie in $(F,F+10^8]$.
Test whether $r^2-F$ is a square in $[1,10^8]$. The counts by index
are as follows, with zeros at $n=1,2,3$ and at $n\ge17$.
\begin{center}
\small
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrrrrr@{}}
\toprule
$n$&4&5&6&7&8&9&10&11&12&13&14&15&16\\
Triples&2&4&9&18&35&51&64&66&33&17&6&4&1\\
\bottomrule
\end{tabular*}
\end{center}
The resulting $310$ triples agree entry by entry with
\cite[Appendix A]{Hotta1}.

\subsection{Logarithms}
Write a positive rational argument $x\ge1$ as $2^jy$ with
$1\le y<2$. For $u=y$ and $u=2$, put $z=(u-1)/(u+1)$. Summing the
geometric majorant of the tail gives the rational enclosure
\[
 0\le\log u-2\sum_{i=0}^{19}\frac{z^{2i+1}}{2i+1}
 \le\frac{2z^{41}}{41(1-z^2)} .
\]
\newpage
\section*{Sources and computational material}
\noindent\textbf{Formal source.}
The links in Section~\ref{sec:input} use a fixed revision of
OpenAI's repository \cite{OAIlean}. The proof of
\leanfile{Cyclic/Bridge.lean}{global\_of\_spectral}
takes as inputs
\leanfile{SpectralBound/Inequality.lean}{Spectral.inequality}
and \leanfile{Cyclic/LocalEstimate.lean}{localBridge}.
The definitions of the jet and the two flag weights appear in
\leanfile{Jets.lean}{Jets.lean} and
\leanfile{Cyclic/Cover.lean}{Cyclic/Cover.lean}.
The proofs for factorials in this paper have not been formalized in Lean.

\smallskip
\noindent\textbf{Computations.}
Sections~\ref{sec:cube} and~\ref{sec:checks} describe the finite tests.
The verification programs, their outputs, and the list of $310$ triples
in Theorem~\ref{thm:shift} are separate from the Hexagon deposit.

\smallskip
\noindent\textbf{Declaration of AI assistance.}
The author wrote the manuscript and directed every stage of the proof,
including the choice of problems, the development of arguments independent
of IUT, and the verification of the finite cases. The text combines the author's writing
with drafts generated by OpenAI's ChatGPT and Codex (based on GPT-6).
The author also used these tools to search the literature, interpret the
Lean source, develop and check arguments, write and run verification
programs, and typeset the paper. The author personally checked and
understood each proof and the reasoning behind each computational exclusion.
The author takes full responsibility for the mathematical arguments,
the computational results, and the final text.

\end{document}